\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}

\usepackage[colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\pd}{\operatorname{pdisc}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\R}{\mathbb R}

\title{On the Fixed-Order Strong Koml\'os Conjecture}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{September 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
The Strong Koml\'os conjecture asserts that every ordered family of Euclidean-unit vectors admits a signing whose signed prefixes have uniformly bounded \(\ell_\infty\)-norm. We disprove this conjecture by constructing explicit finite families with unbounded fixed-order prefix discrepancy. At level \(k\), our integer matrix has \(d_k=2^{2^k-1}\) rows and exactly \(s_k=2^k\) nonzero \(\pm1\) entries per column. Every real coefficient assignment with magnitudes at least one produces a coordinate trajectory of range at least \(s_k\); after normalization, this yields prefix discrepancy at least \(\frac12\sqrt{s_k}=\frac12\sqrt{1+\log_2d_k}\to\infty\). Our construction uses a nested-word amplification with detector columns. It also gives linear lower bounds for sparse binary matrices, square \(N\times N\) examples with discrepancy \(\Omega(\sqrt{\log\log N})\), and separations from ordinary discrepancy and freely reordered prefix discrepancy.
\end{abstract}

\noindent {\bf Use of AI}: The author wrote a draft with an outline of the construction (split each coordinate into a mean and tracker, use nesting to freeze large means, try every possible row tuple and iterate) and fed this draft to ChatGPT and prompted it to work out the details, identify missing gaps and disprove Strong Koml\'os conjecture. The author fixed those missing gaps and iteratively verified and expanded the proofs with ChatGPT. The author is solely responsible for the correctness of the proofs.

\section{Introduction}

For an ordered real matrix \(A=(v_1,\ldots,v_n)\) with columns
\(v_i\in\R^d\), define its \emph{fixed-order prefix discrepancy}
\[
\pd(A)=\min_{\varepsilon\in\{-1,1\}^{n}}
\max_{0\le j\le n}
\norm{\sum_{i=1}^j\varepsilon_i v_i}_\infty.       \tag{1.1}
\]
The signs in (1.1) may depend on the entire ordered matrix; this is an
offline problem, and the input order cannot be changed. The
\emph{strong Koml\'os conjecture} asks whether there is an absolute
constant \(C\) such that \(\pd(A)\le C\) whenever
\(\norm{v_i}_2\le1\), independently of \(d\) and \(n\). It was posed
in this form, and under this name, by Bansal, Jiang, Meka, Singla, and
Sinha~\cite[Open Problem~6.1 in the full version]{Prefix}; Karingula
and Lovett use the same name~\cite{KL}. Prefix balancing questions of
this kind go back to Spencer~\cite{Spencer}.

Ordinary Koml\'os discrepancy controls only the final signed sum. Recent
constant bounds for that problem~\cite{GFL,KL} allow large intermediate
excursions and therefore do not imply a prefix bound; both works note
that their methods do not control prefixes.

For fixed order, Banaszczyk's theorem gives
\(\pd(A)=O(\sqrt{\log d+\log n})\)~\cite{Ban12}, as recorded in
\cite[Theorem~1.1]{Prefix}; the standard row reduction gives the
dimension-free form \(O(\sqrt{\log n})\)~\cite[footnote~1]{KL}.
We are not aware of any previously known lower bound for this offline
problem that grows with \(d\) or \(n\); \cite{Prefix} records
Banaszczyk's bound as the best known result for Open Problem~6.1 and
notes that no separation from ordinary Koml\'os discrepancy was known. Online
discrepancy has a different information pattern: the optimal
\(O(\sqrt{\log n})\) online result~\cite{KRR} does not produce a single
fixed ordered matrix that remains hard when the signing may depend on
the entire input.

\paragraph{Our Results.}
Theorem~\ref{thm:main} gives, for every integer \(k\ge0\), an explicit
ordered matrix \(A_k\) with Euclidean-unit columns and
\(d_k=2^{2^k-1}\) rows such that
\[
\pd(A_k)\ge2^{k/2-1}=\frac12\sqrt{1+\log_2d_k}.
\]
Hence the strong Koml\'os conjecture is false. The conclusion remains
valid if the signs are replaced by arbitrary real coefficients of
magnitude at least one. The length grows extremely rapidly, so the
construction is qualitative rather than efficient. Its most direct
additional consequence is a linear lower bound for \(s\)-sparse binary
matrices (Corollary~\ref{cor:sparse}), which rules out the anticipated
\(O(\sqrt s)\) prefix analogue of Beck--Fiala. We also record a square
\(N\times N\) lower bound of \(\Omega(\sqrt{\log\log N})\) and show
that, on the same family, ordinary discrepancy and freely reordered
prefix discrepancy tend to zero. Thus the obstruction is specifically
one of fixed-order prefixes.

\paragraph{Our Method.}
Every output coordinate comes in a pair; we call the half-sum of a pair
its mean and the half-difference its tracker. Original columns move
only means, detector columns move only trackers, and a nested word
freezes one large mean at each depth before running a detector for
every possible tuple of rows. The amplification lemma
(Lemma~\ref{lem:amp}) doubles the guaranteed excursion at each level.
In effect the construction converts an adaptive adversary into a fixed
sequence by enumerating all of its possible responses, which is the
source of the rapid growth.

\section{The robust amplification construction}

\subsection{The offset-robust prefix property}

Write \([d]=\{1,\ldots,d\}\). For
\(c=(c_1,\ldots,c_n)\in\R^n\), write
\[
S_j(A,c)=\sum_{i=1}^j c_i v_i,\qquad S_0(A,c)=0,
\]
and write \([x]_r\) for the \(r\)-th coordinate of a vector
\(x\in\R^d\). For every fixed coefficient assignment, translating the
finite path coordinatewise gives
\[
\inf_{w\in\R^d}\max_{0\le j\le n}\norm{w+S_j(A,c)}_\infty
=\frac12\max_{1\le r\le d}
\left(\max_{0\le j\le n} [S_j(A,c)]_r
-\min_{0\le j\le n} [S_j(A,c)]_r\right). \tag{2.1}
\]
Indeed, the maximum over \(j\) of \(\norm{w+S_j}_\infty\) is the
largest over \(r\) of the maximum over \(j\) of \(|w_r+[S_j]_r|\), the
infimum over \(w\) decouples across coordinates, and each coordinate is
optimally translated to the midpoint of its minimum and maximum. In
particular the infimum in (2.1) is attained.

\begin{definition}\label{def:PE}
For a nonempty coefficient set \(E\subseteq\R\) and \(a\ge0\), let
\(P_E(A,a)\) denote the statement
\[
\text{for every \(c\in E^n\) and \(w\in\R^d\),}\qquad
\max_{0\le j\le n}\norm{w+S_j(A,c)}_\infty\ge a.       \tag{2.2}
\]
\end{definition}

By (2.1), \(P_E(A,a)\) is equivalent to every permitted coefficient
assignment having some coordinate range at least \(2a\). The arbitrary
offset \(w\) is the key feature that allows sequential copies of the
construction to reuse coordinates.

\subsection{The nested word}

Let \(M=(m_{rj})\) be a \(d\times n\) ordered matrix, with \(d,n\ge1\).
The output coordinates are indexed by triples
\[
(\ell,r,\sigma),
\qquad \ell,r\in[d],\quad \sigma\in\{+,-\}.
\]
There are \(2d^2\) coordinates. Let \(e_{\ell,r,\sigma}\) be the
corresponding coordinate vector.

For every depth \(\ell\in[d]\) and source column \(j\in[n]\), define an
\emph{original} column
\[
O_{\ell,j}=\sum_{r=1}^d m_{rj}
(e_{\ell,r,+}+e_{\ell,r,-}).                    \tag{2.3}
\]
For every tuple \(\rho=(r_1,\ldots,r_d)\in[d]^d\), define a detector
word \(D_{\rho,1},\ldots,D_{\rho,n}\) by
\[
D_{\rho,j}=\sum_{\ell=1}^d m_{\ell j}
(e_{\ell,r_\ell,+}-e_{\ell,r_\ell,-}).          \tag{2.4}
\]
In (2.4), the source row is \(\ell\); the entry \(r_\ell\) chooses only
the physical coordinate pair into which that source row is placed.
Different depths always use disjoint pairs. Thus an original column
\(O_{\ell,j}\) taken with coefficient \(c\) adds \(cm_{rj}\) to both
coordinates of the pair \((\ell,r)\), for every \(r\in[d]\), and
touches no other coordinate; a detector column \(D_{\rho,j}\) taken
with coefficient \(c\) adds \(cm_{\ell j}\) to coordinate
\((\ell,r_\ell,+)\) and subtracts \(cm_{\ell j}\) from coordinate
\((\ell,r_\ell,-)\), for every \(\ell\in[d]\), and touches no other
coordinate.

Let \(Q\) be the concatenation, in lexicographic order, of the \(d^d\)
detector words. Define words \(W_{d+1},W_d,\ldots,W_1\) backwards by
\[
\begin{aligned}
W_{d+1}&=Q,\\
W_\ell&=W_{\ell+1},O_{\ell,1},W_{\ell+1},O_{\ell,2},
\ldots,O_{\ell,n},W_{\ell+1}
\qquad(\ell=d,\ldots,1).
\end{aligned}
\tag{2.5}
\]
The output \(F(M)\) is the matrix whose ordered column word is \(W_1\).
Every physical occurrence in (2.5) receives its own coefficient:
repeated column vectors do not share signs or coefficients. The word is
completely fixed before those coefficients are chosen.

Every original and detector column corresponding to \(M_j\) satisfies
\[
\norm{O_{\ell,j}}_2^2
=\norm{D_{\rho,j}}_2^2
=2\norm{M_j}_2^2.                                     \tag{2.6}
\]
There are no coordinate collisions in either sum. In particular, if
every source column has exactly \(s\) nonzero entries, all equal to
\(\pm1\), then every output column has exactly \(2s\) such entries.

If \(n'\) and \(d'\) are the length and dimension of \(F(M)\), then
\[
d'=2d^2,\qquad
n'=(1+nd^d)(n+1)^{d}-1.                               \tag{2.7}
\]
Indeed, \(|W_{d+1}|=nd^d\) and
\(|W_\ell|=(n+1)|W_{\ell+1}|+n\). Equivalently, $|W_\ell|+1=(1+nd^d)(n+1)^{d+1-\ell}$,
which gives (2.7) at \(\ell=1\).

\subsection{The amplification lemma}

\begin{lemma}[Nested mean--difference amplification]\label{lem:amp}
If \(P_E(M,a)\) holds, then \(P_E(F(M),2a)\) holds.
\end{lemma}

\begin{proof}
Let \(n'\) be the length of \(F(M)\). Fix arbitrary coefficients
\(c\in E^{n'}\) on the physical occurrences in \(F(M)\), and fix an
arbitrary initial offset \(w\in\R^{2d^2}\). For \(0\le t\le n'\) let
\(p(t)=w+S_t(F(M),c)\), and for each pair of physical coordinates write
\[
p_{\ell,r,+}(t)=h_{\ell,r}(t)+z_{\ell,r}(t),\qquad
p_{\ell,r,-}(t)=h_{\ell,r}(t)-z_{\ell,r}(t).           \tag{2.8}
\]
We call \(h_{\ell,r}\) the \emph{mean} and \(z_{\ell,r}\) the
\emph{tracker} of the pair \((\ell,r)\); both are determined by \(c\)
and \(w\). By the description following (2.4), an original column at
depth \(\ell\) changes the depth-\(\ell\) mean vector
\(h_{\ell,\cdot}=(h_{\ell,r})_{r\in[d]}\) by the coefficient of that
physical occurrence times the
corresponding source column, and changes no tracker and no mean at
another depth. A detector column \(D_{\rho,j}\) with coefficient
\(\beta\) changes \(z_{\ell,r_\ell}\) by \(\beta m_{\ell j}\) for every
\(\ell\), and changes no mean and no other tracker.

Consider one occurrence of \(W_\ell\) in the word, for some
\(\ell\in[d]\). By (2.5) it consists of \(n+1\) child occurrences of
\(W_{\ell+1}\) separated by \(O_{\ell,1},\ldots,O_{\ell,n}\), in that
order, and these originals are the only columns in the occurrence that
change \(h_{\ell,\cdot}\). Therefore, if \(h_0\) denotes the value of
\(h_{\ell,\cdot}\) at the start of the occurrence, the values of
\(h_{\ell,\cdot}\) at the starts of the \(n+1\) child occurrences are
\[
h_0,\quad h_0+\alpha_1M_1,\quad\ldots,\quad
h_0+\sum_{j=1}^n \alpha_j M_j,                         \tag{2.9}
\]
where \(\alpha_j\in E\) is the coefficient of the occurrence of
\(O_{\ell,j}\) in question. This is an \(M\)-path with coefficients in
\(E\) and offset \(h_0\), so \(P_E(M,a)\) provides a row
\(r_\ell\in[d]\) and a slot \(s\in\{0,\ldots,n\}\) with
\[
\Bigl|\bigl[h_0+\textstyle\sum_{j\le s}\alpha_jM_j\bigr]_{r_\ell}\Bigr|\ge a.
\tag{2.10}
\]
Throughout the child occurrence of \(W_{\ell+1}\) that starts at slot
\(s\), the mean \(h_{\ell,r_\ell}\) keeps this value, because that
child contains only detectors and originals of depth greater than
\(\ell\).

Begin with the single occurrence of \(W_1\), select a child occurrence
of \(W_2\) as above, and repeat inside the selected child. After \(d\)
steps this produces one occurrence of \(W_{d+1}=Q\) and rows
\(r_1,\ldots,r_d\) such that throughout that occurrence of \(Q\),
\[
|h_{\ell,r_\ell}(t)|\ge a
\qquad(\ell\in[d]),                    \tag{2.11}
\]
each of these \(d\) means being constant there: the selected \(Q\) lies
inside the child selected at every depth, and \(Q\) itself contains no
originals. The selection is a post hoc choice of a witness interval in
the already fixed word; it does not alter the word or its coefficients.

The selected occurrence of \(Q\) contains the detector word indexed by
\(\rho=(r_1,\ldots,r_d)\). During that word, the vector
\((z_{1,r_1},\ldots,z_{d,r_d})\) changes by \(\beta_jM_j\) at the column
\(D_{\rho,j}\) with coefficient \(\beta_j\in E\), so it traces an \(M\)-path
with coefficients in \(E\) and some offset. Earlier detectors may have
changed this offset, which is harmless because \(P_E\) permits every
offset. The initial point of the detector is included as its prefix
zero. Hence, at some prefix of this detector word, some
\(\ell\in[d]\) satisfies
\[
|z_{\ell,r_\ell}(t)|\ge a.        \tag{2.12}
\]
At the same time \(t\), (2.11) holds. The scalar identity
\(\max\{|h+z|,|h-z|\}=|h|+|z|\) then shows that one of the two physical
coordinates of the pair \((\ell,r_\ell)\) has magnitude at least
\(2a\) at time \(t\), that is, \(\norm{p(t)}_\infty\ge2a\).
The coefficient assignment and initial offset were arbitrary, which
is exactly \(P_E(F(M),2a)\). Notice that no detector must start or end
at zero: offset robustness absorbs the effect of earlier copies, while
ancestor means remain frozen on the selected descendant interval and
different depths use disjoint coordinate pairs.
\end{proof}

\section{Counterexamples}

\subsection{The main counterfamily}

\begin{theorem}\label{thm:main}
For every integer \(k\ge0\), there is an explicitly specified finite
ordered integer matrix \(M_k\) with $d_k=2^{2^k-1}\ \text{rows},\ s_k=2^k$
nonzero entries in every column, all belonging to \(\{-1,1\}\), such
that every real coefficient assignment \(|c_i|\ge1\) has a coordinate
whose partial-sum trajectory, including prefix zero, has range at least
\(s_k\). Consequently, \(A_k=M_k/\sqrt{s_k}\) has Euclidean-unit
columns and
\[
\pd(A_k)\ge\frac{\sqrt{s_k}}2
=2^{k/2-1}
=\frac12\sqrt{1+\log_2d_k}\longrightarrow\infty.   \tag{3.1}
\]
\end{theorem}

\begin{proof}
Let \(E=\{c\in\R:|c|\ge1\}\), take \(M_0=[1]\), and define
\(M_{k+1}=F(M_k)\). For \(c\in E\), $\max\{|w|,|w+c|\}\ge |c|/2\ge1/2$,
so \(P_E(M_0,1/2)\) holds. Lemma~\ref{lem:amp} gives
\[
P_E(M_k,2^{k-1}).                  \tag{3.2}
\]
By (2.1), every permitted path therefore has maximum coordinate range
at least \(2^k\).

Equations (2.6) and (2.7) give
\[
s_{k+1}=2s_k,\qquad d_{k+1}=2d_k^2,\qquad s_0=d_0=1.
\]
Thus \(s_k=2^k\). Writing \(e_k=\log_2d_k\) gives
\(e_{k+1}=1+2e_k\) and \(e_0=0\), hence
\(d_k=2^{2^k-1}\). Every recursively specified
length is finite. Dividing by \(\sqrt{s_k}\) makes every column have
Euclidean norm exactly one. Applying (3.2) with zero offset and
coefficients \(\varepsilon_i\in\{-1,1\}\) proves (3.1). Since the lower
bound is positive, its witness cannot be the empty prefix.
\end{proof}

The construction is explicit and finite, although its length grows
extremely rapidly.

\subsection{Sparse instances}

The unnormalized matrices also answer the prefix version of the Beck--Fiala
problem in the negative. In~\cite{Prefix} it is asked whether \(s\)-sparse
inputs admit a prefix bound analogous to the Beck--Fiala bound
\(O(s)\), and it is noted that a positive answer to their Open
Problem~6.1 would give \(O(\sqrt s)\).

\begin{corollary}[Sparse matrices]\label{cor:sparse}
For every integer \(k\ge0\), the unnormalized matrix \(M_k\) has entries in
\(\{-1,0,1\}\), exactly \(s_k=2^k\) nonzero entries in every column,
and
\[
\pd(M_k)\ge\frac{s_k}2.                                   \tag{3.3}\label{eq:sparse}
\]
Splitting every row into its positive and negative parts gives a matrix
\(\widetilde M_k\) with entries in \(\{0,1\}\), \(2d_k\) rows, exactly
\(s_k\) nonzero entries in every column, and
\(\pd(\widetilde M_k)\ge s_k/4\). Consequently, for every integer \(s\ge1\)
there is a matrix with entries in \(\{0,1\}\) and at most \(s\) nonzero
entries per column whose fixed-order prefix discrepancy exceeds
\(s/8\).
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} gives, for every signing, a coordinate of the
unnormalized path whose range is at least \(s_k\). Since the path starts at
zero, that coordinate has magnitude at least \(s_k/2\) at some prefix,
which is \eqref{eq:sparse}. Write \(M_k=M_k^+-M_k^-\) with \(M_k^\pm\) having
entries in \(\{0,1\}\) and disjoint supports, and let
\(\widetilde M_k\) be \(M_k^+\) stacked over \(M_k^-\). Every column of
\(\widetilde M_k\) has exactly \(s_k\) ones. For every signing
\(\varepsilon\) and prefix \(j\),
\[
\norm{\textstyle\sum_{i\le j}\varepsilon_i(M_k)_i}_\infty
\le\norm{\textstyle\sum_{i\le j}\varepsilon_i(M_k^+)_i}_\infty
+\norm{\textstyle\sum_{i\le j}\varepsilon_i(M_k^-)_i}_\infty
\le2\norm{\textstyle\sum_{i\le j}\varepsilon_i(\widetilde M_k)_i}_\infty,
\]
so \(\pd(\widetilde M_k)\ge\pd(M_k)/2\ge s_k/4\). For the last claim,
given an integer \(s\ge1\), choose \(k\) with \(2^k\le s<2^{k+1}\); then
\(\widetilde M_k\) has at most \(s\) nonzero entries per column and
\(\pd(\widetilde M_k)\ge2^k/4>s/8\).
\end{proof}

Thus the fixed-order prefix discrepancy of \(s\)-sparse binary matrices
is not \(O(\sqrt s)\), and not \(o(s)\); the known upper bounds
\(\min\{O(d),O(\sqrt{s\log(dn)})\}\) recorded in \cite{Prefix} are of
order \(s\) or larger on these instances, because
\(\log_2 d_k=s_k-1\).

\subsection{Square instances}

For completeness, the construction can be padded to square matrices.

\begin{corollary}[Square matrices]\label{cor:square}
For every integer \(N\ge1\), there is an \(N\times N\) real matrix
\(B_N\) with Euclidean-unit columns such that
\[
\pd(B_N)\ge\frac1{2\sqrt2}
\sqrt{1+\log_2\log_2(N+1)}.                      \tag{3.4}
\]
\end{corollary}

\begin{proof}
Let \(n_k\) be the number of columns of \(M_k\). We claim
\[
n_k+1\le2^{d_k}.               \tag{3.5}
\]
We prove (3.5) simultaneously with \(d_k\le n_k\). Both hold with
equality for \(k=0\). For the induction step, set
\[
n=n_k,\qquad d=d_k,\qquad n'=n_{k+1},\qquad d'=d_{k+1}.
\]
If \(n+1\le2^d\), then (2.7) gives
\[
\begin{aligned}
n'+1
&=(1+nd^d)(n+1)^{d}\\
&\le d^d(n+1)^{d+1}\\
&\le2^{d\log_2d+d(d+1)}
\le2^{2d^2}=2^{d'},
\end{aligned}
\]
where the first inequality uses
\(1+nd^d\le(n+1)d^d\), and the last is equivalent to
\(\log_2d+1\le d\). Also, if \(n\ge d\), then the recurrence gives $n'\ge nd(n+1)\ge2d^2=d'$,
so both assertions propagate. The lengths increase without bound.

Choose \(k\) with \(n_k\le N<n_{k+1}\). By (3.5), $N+1\le n_{k+1}<n_{k+1}+1\le2^{d_{k+1}}$, and therefore
\[
1+\log_2\log_2(N+1)
\le1+\log_2d_{k+1}
=2s_k.                                                 \tag{3.6}
\]
Pad \(A_k\) with zero rows to dimension \(N\), which is possible
because \(d_k\le n_k\le N\), then append \(N-n_k\) copies of the unit
coordinate column \(e_1\). Every signing of the resulting \(N\times N\)
matrix \(B_N\) restricts to a signing of its initial \(A_k\) block, and
the prefixes of that block are among the prefixes of \(B_N\), so
\(\pd(B_N)\ge\pd(A_k)\). Combining (3.1) and (3.6) proves the result.
\end{proof}

\section{Model separation}\label{sec:model-separation}

For an ordered matrix \(A=(A_1,\ldots,A_n)\), let
\[
\disc(A)=\min_{\varepsilon\in\{-1,1\}^{n}}
\norm{\sum_{i=1}^n\varepsilon_i A_i}_\infty
\]
denote its ordinary final-sum discrepancy.

\begin{proposition}\label{prop:separation}
Let \(n_k\) be the number of columns of the basic family
\(A_k=M_k/\sqrt{s_k}\). Then
\[
\disc(A_k)=\frac1{\sqrt{s_k}},                    \tag{4.1}\label{eq:ordinary-separation}
\]
and its freely reordered prefix discrepancy is
\[
\min_{\substack{\pi\in\mathfrak S_{n_k}\\
\varepsilon\in\{-1,1\}^{n_k}}}
\max_{0\le j\le n_k}
\norm{\sum_{i=1}^j\varepsilon_i(A_k)_{\pi(i)}}_\infty
=\frac1{\sqrt{s_k}}.                              \tag{4.2}\label{eq:reorder-separation}
\]
\end{proposition}

\begin{proof}
We first prove simultaneously by induction on \(k\) that:
\begin{enumerate}
\item[(a)] \(n_k\) is odd;
\item[(b)] for \(j_k=(n_k+1)/2\), there is a nonnegative row vector
\(f_k\), supported on exactly \(s_k\) rows and equal to \(1/s_k\) on
its support, such that
\[
f_k^{\mathsf T}M_k=e_{j_k}^{\mathsf T};                 \tag{4.3}\label{eq:central-witness}
\]
where \(e_{j_k}\) is the \(j_k\)-th standard basis vector of
\(\R^{n_k}\); in particular, the entries of \(f_k\) sum to one;
\item[(c)] among the column types of \(M_k\), where two columns have
the same type when they are equal as vectors, exactly one type has odd
multiplicity, namely the type of the central column \((M_k)_{j_k}\).
\end{enumerate}
For \(M_0=[1]\), all three assertions hold with \(f_0=(1)\).

Suppose they hold for the source matrix \(M=M_k\), and write
\(d=d_k\), \(n=n_k\), \(s=s_k\), and \(j=(n+1)/2\). Let \(f\) be the
vector in (b). By (2.7), $n'+1=(1+nd^d)(n+1)^d$
is even, so the output length \(n'\) is odd. Define \(g\) on the output
coordinates by
\[
g_{1,r,+}=g_{1,r,-}=f_r/2,\qquad
g_{\ell,r,\sigma}=0\quad(\ell>1).
\]
Then \(g\) is nonnegative, has total mass one, and is supported on
\(2s\) rows with value \(1/(2s)\) on its support. Every detector
cancels against \(g\), because the two coordinates of each supported
pair have equal weight. Every original at depth greater than one is
disjoint from the support of \(g\), while
\(g^{\mathsf T}O_{1,i}=f^{\mathsf T}M_i\). Consequently,
\(g^{\mathsf T}F(M)\) is the indicator of the single physical
occurrence of \(O_{1,j}\) in \(W_1\). If \(L=|W_2|\), that occurrence
is at position
\[
j(L+1)=\frac{(n+1)(L+1)}2=\frac{n'+1}2,
\]
because \(n'+1=(n+1)(L+1)\). This proves (b) for the output and also
identifies its central column.

It remains to verify (c). An original column \(O_{\ell,i}\) occurs
\((n+1)^{\ell-1}\) times, once in each occurrence of \(W_\ell\), and
each specified detector column \(D_{\rho,i}\) occurs
\((n+1)^d\) times, once in each occurrence of \(Q\). Since \(n+1\) is
even, all these multiplicities are even except those of the depth-one
originals, which occur once. Every source column is nonzero, so no
detector equals an original: a detector has opposite nonzero entries
on at least one coordinate pair, whereas an original has equal entries
on every pair. Originals at different depths have disjoint nonzero
supports. Collisions among detector types only add even
multiplicities. Therefore the parity of the multiplicity of the type
of \(O_{1,i}\) equals the parity of the multiplicity of the type of
\(M_i\), and every other output type has even multiplicity. The map
\(M_i\mapsto O_{1,i}\) is injective on column types, so the unique odd
output type is the image of the unique odd source type. By the
inductive hypothesis and the preceding identification of the central
column, this is precisely the type of the central output column. This
completes the simultaneous induction.

For every signing \(\varepsilon\), \eqref{eq:central-witness} and the
fact that \(f_k\) is a probability vector give
\[
\norm{M_k\varepsilon}_\infty
\ge |f_k^{\mathsf T}M_k\varepsilon|
=|\varepsilon_{j_k}|=1.                   \tag{4.4}
\]
Conversely, pair equal-column occurrences and give opposite signs to
each pair, leaving one occurrence of the unique odd type unpaired. The
final sum is that one unnormalized column and has \(\ell_\infty\)-norm one.
This proves \eqref{eq:ordinary-separation} after normalization.

For \eqref{eq:reorder-separation}, place each equal pair consecutively
with opposite signs and put the unpaired occurrence last. Every
unnormalized prefix is then either zero or one signed column, so its
norm is at most one. Conversely, under any permutation and signing the
first prefix has norm one. Division by \(\sqrt{s_k}\) proves
\eqref{eq:reorder-separation}.
\end{proof}



\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{0pt}

\bibitem{Ban12}
W. Banaszczyk,
\emph{On series of signed vectors and their rearrangements},
Random Structures Algorithms 40 (2012), no.~3, 301--316.

\bibitem{Prefix}
N. Bansal, H. Jiang, R. Meka, S. Singla, and M. Sinha,
\emph{Prefix Discrepancy, Smoothed Analysis, and Combinatorial Vector
Balancing},
in \emph{13th Innovations in Theoretical Computer Science Conference},
LIPIcs 215, article 13, 2022.
\url{https://doi.org/10.4230/LIPIcs.ITCS.2022.13}.
Full version: arXiv:2111.07049,
\url{https://arxiv.org/abs/2111.07049}.

\bibitem{GFL}
S. Guo, E. X. Fang, and J. Lu,
\emph{Vector Balancing via Directional Total Variation},
arXiv:2609.11189, 2026.
\url{https://arxiv.org/abs/2609.11189}.

\bibitem{KL}
S. R. Karingula and S. Lovett,
\emph{An Elementary Proof of the Koml\'os Conjecture},
arXiv:2609.20979, 2026.
\url{https://arxiv.org/abs/2609.20979}.

\bibitem{KRR}
J. Kulkarni, V. Reis, and T. Rothvoss,
\emph{Optimal Online Discrepancy Minimization},
in \emph{Proceedings of the 56th Annual ACM Symposium on Theory of
Computing (STOC 2024)}, 1832--1840, 2024.
\url{https://doi.org/10.1145/3618260.3649720}.
arXiv:2308.01406.
\url{https://arxiv.org/abs/2308.01406}.

\bibitem{Spencer}
J. Spencer,
\emph{Balancing games},
J. Combin. Theory Ser. B 23 (1977), no.~1, 68--74.

\end{thebibliography}
\end{document}